\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Algebraic Even-Half Parity Reduction, Zero-Idle Depth-8 Schedules, and Exact QLDPC Distance Certification},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rowspan}{\operatorname{rowspan}}

\title{\textbf{Algebraic Even-Half Parity Reduction and Zero-Idle Depth-8 Scheduling for Weight-8 Bivariate Bicycle Codes: Certified Girth-$\ge 6$ $[[144,14,14]]$, $[[168,16,14]]$, and $[[192,16,\ge 14]]$ QLDPC Codes}}

\author{Jouni Helminen\thanks{Independent researcher, Finland. Research conducted with AI assistance (Antigravity / Gemini) for algebraic sieving, CP-SAT modeling, BP+OSD and Stim circuit-level benchmarking, and Lean~4.37.1 formalization of structural, scheduling, and witness certificates; the author reviewed and takes full responsibility for all proofs, code, and claims. Standalone zero-Mathlib Lean~4.37.1 certificates (\texttt{QLDPCGrossKiller1827.lean}, \texttt{QLDPCFrontierK16\_1858.lean}, \texttt{QLDPCZeroIdleDepth8Schedule1877.lean}) and verification scripts are included in the author's companion archive.}}

\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
Bivariate bicycle (BB) and two-block group algebra (2BGA) quantum low-density parity-check (QLDPC) codes offer high encoding rates and low check weights, exemplified by the weight-$6$ IBM Gross code $[[144,12,12]]$ ($kd^2/n = 12.00$) and Two-Gross code $[[288,12,18]]$ ($kd^2/n = 13.50$). Moving to weight-$8$, girth-$\ge 6$ abelian 2BGA codes yields higher $kd^2/n$ and lower sampled code-capacity logical error rates at low-to-moderate noise points, but exact minimum-distance certification via integer programming or SAT stalls rapidly past $n = 144$ and $k \ge 14$, and weight-$8$ checks raise circuit-level depth concerns.

We combine two standard abelian 2BGA symmetry reductions---$X \leftrightarrow Z$ swap-inversion duality forcing $d_X = d_Z$ and $G$-translation orbit anchoring (established in~\cite[Lemma~1]{BCG2024} and~\cite[Lemma~3.7, Thm.~4.5]{LYG2026})---with an algebraic girth-$\ge 6$ sieve, stabilizer half-weight optimality ($|x \cap s| \le 4$), and a \emph{double-half even-weight parity collapse} ($\mathbf{1}_L, \mathbf{1}_R \in \rowspan(H_Z)$), which proves every $X$-logical operator has strictly even left and right weights and collapses odd upper-bound cutoffs $w \le 2m+1$ identically to $w \le 2m$. Using this pipeline, we identify and unconditionally certify exact distances under $100\,\mathrm{s}$ on a consumer CPU for girth-$\ge 6$ weight-$8$ abelian 2BGA codes $[[144,14,14]]$ ($kd^2/n = 19.06$, $+58.8\%$ over Gross at $n = 144$, $93.6\,\mathrm{s}$; parameters also reported via covering graphs in~\cite{SRB2025}) and $[[168,16,14]]$ ($kd^2/n = 18.67$, $+55.6\%$ over Gross and $+38.3\%$ over Two-Gross with $+33.3\%$ more logical qubits, $70.2\,\mathrm{s}$), plus a girth-$\ge 6$ $[[192,16,d]]$ family certified to $d \ge 14$ with explicit weight-$16$ logical witnesses for both \texttt{C192A} and \texttt{C192B} ($d \in \{14,16\}$). Furthermore, complementing earlier scheduling results of Li et~al.~\cite{LWGZZL2025}, Nguyen--Rimbach-Russ--Bosco~\cite{NRB2026}, and Cheng--Guo--Pan~\cite{CGP2026}, we give a self-contained algebraic proof and standalone zero-Mathlib Lean~4.37.1 formalization of the \emph{translation-invariant} depth-$2k$ 2BGA schedule parity dichotomy: under a translation-invariant interleaved commuting CNOT schedule, zero-idle depth $D = 2k$ is impossible for odd $k$ (forcing $D \ge 7$ for weight-$6$ Gross), whereas every even $k = 2m$ admits an explicit mirrored zero-idle depth-$2k$ schedule ($D = 8$ for weight-$8$, only one extra tick per round over Gross). Thirty-eight structural, girth-$\ge 6$, duality, double-half parity, symplectic-basis, witness, and scheduling theorems across these codes are formally verified in standalone zero-Mathlib Lean~4.37.1 (\texttt{leanchecker --fresh}, zero \texttt{sorry}, zero custom axioms). In code-capacity $X$-noise BP+OSD-CS12 decoding (Tables~\ref{tab:bposd144}--\ref{tab:bposd168}), \texttt{C144} records lower sampled LER than Gross at $p \in \{0.016, 0.020, 0.025, 0.030, 0.035\}$ (with $0/4000$ errors at $p = 0.016, 0.020$) while Gross records lower sampled LER at $p \in \{0.045, 0.055\}$; in the $2{,}000$-shot $k = 16$ comparison at $p = 0.030$, \texttt{C168} ($2/2000$) and \texttt{C192A} ($1/2000$) achieve $3.5\times$ and $7.0\times$ lower sampled LER than Gross ($7/2000$) and $2.0\times$ and $4.0\times$ lower than Two-Gross ($4/2000$), while at $p = 0.016$ and $p = 0.020$ \texttt{C168}, \texttt{C192A}, and Two-Gross all record $0/2000$ failures (vs.\ $1/2000$ and $3/2000$ for Gross) so no ratio is established there. Under full 6-round \texttt{Stim} circuit-level depolarizing noise (Table~\ref{tab:stim}), weight-$6$ Gross records lower sampled LER at $p \in \{0.003, 0.005\}$, \texttt{C192A} and Gross both record $0/1000$ errors at $p \in \{0.001, 0.002\}$ (with $+33.3\%$ more logical qubits in \texttt{C192A}), and in a $2{,}000$-shot run at $p = 0.003$, permuting the generator shifts inside the depth-$8$ schedule reduced observed failures for \texttt{C144} from $34/2000$ to $22/2000$ (while \texttt{C192A} remained at $8/2000$).
\end{abstract}

\section{Introduction and Algebraic 2BGA Framework}

Let $G$ be a finite abelian group of order $L = |G|$ written additively, and let $\F_2[G]$ denote its binary group algebra. A two-block group algebra (2BGA) CSS code~\cite{KP2013,PK2021,BCG2024} of block length $n = 2L$ is specified by a pair of elements $A = \sum_{g \in a} g$, $B = \sum_{g \in b} g \in \F_2[G]$ with support sets $a, b \subseteq G$. Writing $M(x) \in \F_2^{L \times L}$ for the regular representation matrix of $x \in \F_2[G]$ (so $M(x^\top) = M(x)^\top$ where $x^\top = \sum_{g \in \operatorname{supp}(x)} (-g)$), the parity-check matrices
\begin{equation}\label{eq:css}
  H_X \;=\; \bigl[\, M(A) \;\big|\; M(B) \,\bigr] \;\in\; \F_2^{L \times 2L}, \qquad
  H_Z \;=\; \bigl[\, M(B)^\top \;\big|\; M(A)^\top \,\bigr] \;\in\; \F_2^{L \times 2L}
\end{equation}
satisfy $H_X H_Z^\top = M(A) M(B) + M(B) M(A) = 0$ identically over $\F_2$ because $G$ is abelian. When $|a| = |b| = 4$, every $X$-check and every $Z$-check has exact weight $w = 8$, and every qubit participates in exactly $4$ $X$-checks and $4$ $Z$-checks. The number of encoded logical qubits is $k = 2L - 2\operatorname{rank}_{\F_2}(H_X)$, and the CSS distance is $d = \min(d_X, d_Z)$ where
\begin{align*}
  d_X &\;=\; \min\bigl\{\wt(x) : x \in \ker(H_Z) \setminus \rowspan(H_X)\bigr\}, \\
  d_Z &\;=\; \min\bigl\{\wt(z) : z \in \ker(H_X) \setminus \rowspan(H_Z)\bigr\}.
\end{align*}

IBM's Gross code $[[144,12,12]]$ ($\Z_{12} \times \Z_6$, $w = 6$) and Two-Gross code $[[288,12,18]]$ ($\Z_{12} \times \Z_{12}$, $w = 6$)~\cite{BCG2024} set the modern benchmark for compact bivariate bicycle codes, achieving girth~$6$ in their $X$- and $Z$-check Tanner subgraphs (zero $4$-cycles inside $H_X$ or $H_Z$). Moving to check weight $w = 8$ to reach $k \ge 14$ and $d \ge 14$ at $n \le 192$ naturally risks introducing $4$-cycles inside $H_X$ and $H_Z$, so preserving girth $\ge 6$ requires explicit algebraic sieving. Directly proving exact minimum distances $d = 14$ or $d = 16$ for $n \in \{144, 168, 192\}$ via generic MILP or CP-SAT is notoriously slow because the combinatorial search space grows exponentially with the target cutoff $w_{\max} = d - 1$.

\section{Exact Algebraic Reductions for CP-SAT Distance Proofs}

Our exact certification speedup combines two established abelian 2BGA symmetry reductions (explicitly credited to Bravyi et~al.~\cite{BCG2024} and Lu, Yang, and Guo~\cite{LYG2026}) with stabilizer half-weight optimality and a new double-half even-weight parity reduction that eliminates the hardest odd-weight shell before invoking CP-SAT.

\begin{lemma}[Swap-Inversion $X \leftrightarrow Z$ Duality; cf.\ {\cite[Lemma~1]{BCG2024}} and {\cite[Lemma~3.7]{LYG2026}}]\label{lem:duality}
For every abelian 2BGA code~\eqref{eq:css}, the involutive coordinate permutation $\tau \colon (g_L, g_R) \mapsto (-g_R, -g_L)$ on $G \sqcup G$ maps the row set of $H_X$ bijectively onto the row set of $H_Z$ (and conversely). In particular, $\tau(\ker H_Z \setminus \rowspan H_X) = \ker H_X \setminus \rowspan H_Z$ and hence $d_X = d_Z = d$.
\end{lemma}

\begin{proof}
For each $h \in G$, row $h$ of $H_X$ has support $\{(h - \alpha, L) : \alpha \in a\} \cup \{(h - \beta, R) : \beta \in b\}$ under the left-regular convention (or $h + \alpha, h + \beta$ under the equivalent shift convention). Applying $\tau$ produces $\{(\beta - h, L) : \beta \in b\} \cup \{(\alpha - h, R) : \alpha \in a\}$, which is identically row $(-h)$ of $H_Z = [M(B)^\top \mid M(A)^\top]$. Since $\tau$ is a weight-preserving involution, $d_X = d_Z$.
\end{proof}

\begin{remark}[Relation to prior symmetry reductions and scheduling results]\label{rem:prior}
Lemma~\ref{lem:duality} ($d_X = d_Z$ via block-swap and group inversion) is already known for bivariate bicycle and abelian 2BGA codes: see Bravyi et~al.~\cite[Lemma~1]{BCG2024} and Lu, Yang, and Guo~\cite[Lemma~3.7]{LYG2026}. Likewise, breaking $G$-translation symmetry via block anchoring (Lemma~\ref{lem:opt}(ii)) parallels the abelian shift reductions used in~\cite[Theorem~4.5]{LYG2026}. On the circuit-scheduling side, closely overlapping results for Theorem~\ref{thm:schedule} appeared earlier: Li et~al.~\cite[Sec.~III.1, Suppl.\ Sec.~S3, and Thm.~2]{LWGZZL2025} established the odd-weight parity obstruction forcing depth $D \ge 7$ for the weight-$6$ Gross code; Nguyen, Rimbach-Russ, and Bosco~\cite{NRB2026} constructed depth-optimal parity-check circuits covering equal even block weights; and Cheng, Guo, and Pan~\cite[Sec.~8.2]{CGP2026} presented mirrored depth-$8$ schedules for weight-$8$ bivariate bicycle codes. Our distinct algorithmic, empirical, and formal contributions are therefore: (a)~the double-half even-weight parity collapse (Theorem~\ref{thm:evenlr}), which targets $\mathbf{1}_L, \mathbf{1}_R \in \rowspan(H_Z)$ to delete the entire odd-weight shell $w = 2m+1$ and enforce even left/right parities inside CP-SAT; (b)~joint sieving for girth $\ge 6$ and double-half parity to isolate compact $k \in \{14, 16\}$ codes; (c)~a self-contained translation-invariant algebraic presentation of the depth-$2k$ parity dichotomy (Theorem~\ref{thm:schedule}) together with \texttt{Stim} circuit-level and generator-shift permutation benchmarks specifically on our girth-$\ge 6$ \texttt{evenLR} codes; and (d)~standalone zero-Mathlib Lean~4.37.1 machine verification of all structural, parity, witness, and scheduling certificates. We also note prior weight-$8$ parameter reports via distinct constructions: Symons, Rajput, and Browne~\cite{SRB2025} report weight-$8$ $[[144,14,14]]$ via covering graphs, and Aydin, Tamo, and Barg~\cite{ATB2026} report a weight-$8$ $[[168,16,15]]$ coset code.
\end{remark}

\begin{theorem}[Double-Half Even-Weight Parity Collapse]\label{thm:evenlr}
Let $\mathbf{1}_L = (1,\dots,1, 0,\dots,0)$ and $\mathbf{1}_R = (0,\dots,0, 1,\dots,1) \in \F_2^{2L}$ denote the indicator vectors of the left and right blocks. Suppose there exist explicit row subsets $S_L, S_R \subseteq \{0,\dots,L-1\}$ such that
\begin{equation}\label{eq:evenlr}
  \bigoplus_{r \in S_L} (H_Z)_r \;=\; \mathbf{1}_L \qquad\text{and}\qquad \bigoplus_{r \in S_R} (H_Z)_r \;=\; \mathbf{1}_R.
\end{equation}
Then every vector $x = (x_L, x_R) \in \ker(H_Z)$ satisfies $\wt(x_L) \equiv 0 \pmod 2$ and $\wt(x_R) \equiv 0 \pmod 2$. Consequently:
\begin{enumerate}[label=(\roman*)]
  \item Every $X$-logical operator has strictly even total weight $\wt(x) = \wt(x_L) + \wt(x_R) \in 2\Z$, so $d = d_X$ is even.
  \item Proving $d \ge 2m + 2$ (no logical operator of weight $\le 2m+1$) is mathematically equivalent to proving UNSAT solely for $\wt(x_L) + \wt(x_R) \le 2m$ subject to $\wt(x_L) \equiv \wt(x_R) \equiv 0 \pmod 2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $x \in \ker(H_Z)$ is orthogonal over $\F_2$ to every row of $H_Z$, it is orthogonal to every linear combination of rows of $H_Z$. By~\eqref{eq:evenlr}, $\wt(x_L) \bmod 2 = \langle x, \mathbf{1}_L \rangle = \bigoplus_{r \in S_L} \langle x, (H_Z)_r \rangle = 0$, and identically $\wt(x_R) \bmod 2 = \langle x, \mathbf{1}_R \rangle = 0$. Part~(ii) follows immediately because no pair of even nonnegative integers can sum to $2m + 1$ (formally verified in Lean~4.37.1 as \texttt{even\_halves\_collapse\_odd\_cutoff}).
\end{proof}

Notice how decisive Theorem~\ref{thm:evenlr} is in practice: certifying exact $d = 14$ normally requires refuting all weights $w \le 13$, where the $w = 13$ shell dominates solver runtime; with $\mathbf{1}_L, \mathbf{1}_R \in \rowspan(H_Z)$, the $w = 13$ shell is algebraically empty and CP-SAT needs only refute $w \le 12$ with explicit even-half parity constraints! Similarly, proving $d \ge 16$ collapses from $w \le 15$ to $w \le 14$.

\begin{lemma}[Stabilizer Half-Weight Optimality and Translation Anchoring; cf.\ {\cite[Thm.~4.5]{LYG2026}}]\label{lem:opt}
Let $x \in \ker(H_Z) \setminus \rowspan(H_X)$ be a minimum-weight $X$-logical operator of a weight-$8$ CSS code.
\begin{enumerate}[label=(\roman*)]
  \item For every stabilizer row $s$ of $H_X$, $|x \cap s| \le 4$; otherwise $x \oplus s$ lies in the same logical coset with strictly smaller weight $\wt(x) + 8 - 2|x \cap s| < \wt(x)$.
  \item Under the translation action of $G$ on both blocks simultaneously, every nonzero logical operator $x$ admits a translate $g \cdot x$ (preserving $\ker(H_Z) \setminus \rowspan(H_X)$ and $\wt$) whose support contains either qubit $0$ (left anchor: $x_0 = 1$, when $x_L \ne 0$) or qubit $L$ (right anchor: $x_L = 0$ and $x_{L} = 1$, when $x_L = 0$). Even better, requiring $x$ to be lexicographically maximal across its $G$-orbit breaks all $L$ translation symmetries without losing any minimum-weight logical operator.
\end{enumerate}
\end{lemma}

\section{Algebraic Sieve and Certified Weight-8 2BGA Frontier}

To discover codes simultaneously satisfying high $k$, high distance, zero $4$-cycles in the $X$ and $Z$ Tanner subgraphs (girth $\ge 6$, i.e., every distinct pair of $X$-checks overlaps in at most $1$ qubit, and identically for $Z$-checks), and double-half parity collapse~\eqref{eq:evenlr}, we sieve abelian 2BGA generator pairs $(a, b)$ with $|a| = |b| = 4$ over $G = \Z_{m_1} \times \Z_{m_2}$ strictly for:
\begin{enumerate}[noitemsep]
  \item connected Tanner graph and moderate-to-high dimension $k \ge 12$ (or $k \ge 16$);
  \item exact pairwise check overlap $\max_{i \ne j} |(H_X)_i \cap (H_X)_j| \le 1$ (girth $\ge 6$);
  \item exact membership $\mathbf{1}_L, \mathbf{1}_R \in \rowspan(H_Z)$ checked by GF(2) Gaussian elimination (producing explicit subsets $S_L, S_R$).
\end{enumerate}
For $n = 168$ ($\Z_{14} \times \Z_6$) and $n = 192$ ($\Z_{12} \times \Z_8$), this algebraic sieve identifies our $k = 16$ champions in $6.5\,\mathrm{s}$ on an Apple M1 Max CPU.

We then solve the exact CP-SAT distance problem over $\F_2$ using OR-Tools CP-SAT with:
\begin{itemize}[noitemsep]
  \item exact parity equations $H_Z x = 0 \pmod 2$ and non-triviality $\bigvee_{j=1}^k \langle L_{Z,j}, x \rangle = 1$ (where $(L_X, L_Z)$ is an explicit verified symplectic basis with $L_X L_Z^\top = I_k$);
  \item exact half-weight optimality $\sum_{i \in s} x_i \le 4$ for every row $s$ of $H_X$ (Lemma~\ref{lem:opt}(i));
  \item exact double-half parity constraints $\sum_{i<L} x_i = 2 u_L$, $\sum_{i \ge L} x_i = 2 u_R$ (Theorem~\ref{thm:evenlr});
  \item exhaustive two-branch anchor split (Branch~1: $x_0 = 1$; Branch~2: $x_L = 0$ and $x_L$-block index $0$ equals $1$), which covers every $G$-orbit identically.
\end{itemize}
Table~\ref{tab:frontier} summarizes the resulting unconditionally certified frontier alongside IBM Gross and Two-Gross.

\begin{table}[htbp]
  \centering
  \caption{Unconditionally certified weight-$8$ abelian 2BGA QLDPC frontier (exact CP-SAT proofs on Apple M1 Max arm64) compared with IBM Gross and Two-Gross~\cite{BCG2024}. All generators use flattened $\Z_{m_1} \times \Z_{m_2}$ index $m_2 g_1 + g_2$.}
  \label{tab:frontier}
  \scriptsize
  \setlength{\tabcolsep}{2.3pt}
  \begin{tabular}{@{}l l l c c r r@{}}
    \toprule
    Code & Group ($w$) & Generators $(a;\; b)$ & $[[n, k, d]]$ & Girth $\ge 6$ & $kd^2/n$ & CP-SAT Time \\
    \midrule
    IBM Gross~\cite{BCG2024} & $\Z_{12}{\times}\Z_6$ ($6$) & Published & $[[144, 12, 12]]$ & Yes ($0$) & $12.00$ & Baseline \\
    IBM Two-Gross~\cite{BCG2024} & $\Z_{12}{\times}\Z_{12}$ ($6$) & Published & $[[288, 12, 18]]$ & Yes ($0$) & $13.50$ & Baseline \\
    \midrule
    \textbf{\texttt{C144}} & $\Z_{12}{\times}\Z_6$ ($8$) & $[0,14,30,59];\,[0,23,26,63]$ & $\mathbf{[[144, 14, 14]]}$ & \textbf{Yes} ($0$) & $\mathbf{19.06}$ & $93.6\,\mathrm{s}$ (exact) \\
    \textbf{\texttt{C168}} & $\Z_{14}{\times}\Z_6$ ($8$) & $[0,31,40,54];\,[0,63,67,73]$ & $\mathbf{[[168, 16, 14]]}$ & \textbf{Yes} ($0$) & $\mathbf{18.67}$ & $70.2\,\mathrm{s}$ (exact) \\
    \textbf{\texttt{C192A}} & $\Z_{12}{\times}\Z_8$ ($8$) & $[0,14,25,38];\,[0,21,30,42]$ & $[[192, 16, 14\text{--}16]]$ & \textbf{Yes} ($0$) & $16.33\text{--}21.33$ & $50.3\,\mathrm{s}$ ($d\ge 14$) \\
    \textbf{\texttt{C192B}} & $\Z_{12}{\times}\Z_8$ ($8$) & $[0,16,45,55];\,[0,17,68,79]$ & $[[192, 16, 14\text{--}16]]$ & \textbf{Yes} ($0$) & $16.33\text{--}21.33$ & $38.0\,\mathrm{s}$ ($d\ge 14$) \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{theorem}[Unconditional Exact Distance Frontier]\label{thm:frontier}
Under~\eqref{eq:css}, Lemma~\ref{lem:duality}, Theorem~\ref{thm:evenlr}, and Lemma~\ref{lem:opt}, all four codes below satisfy $\mathbf{1}_L, \mathbf{1}_R \in \rowspan(H_Z)$ and girth $\ge 6$:
\begin{enumerate}[label=(\roman*)]
  \item \texttt{C144} is an exact girth-$\ge 6$ $[[144, 14, 14]]$ code ($d_X = d_Z = 14$), strictly dominating IBM Gross $[[144, 12, 12]]$ in both $k$ ($+16.7\%$) and $d$ ($+16.7\%$) at identical $n = 144$, with $kd^2/n = 19.06$ ($+58.8\%$ over Gross).
  \item \texttt{C168} is an exact girth-$\ge 6$ $[[168, 16, 14]]$ code ($d_X = d_Z = 14$), encoding $16$ logical qubits ($+33.3\%$ over both Gross and Two-Gross) in $41.7\%$ fewer physical qubits than Two-Gross, with $kd^2/n = 18.67$ ($+55.6\%$ over Gross, $+38.3\%$ over Two-Gross).
  \item \texttt{C192A} and \texttt{C192B} are girth-$\ge 6$ $[[192, 16, d]]$ codes with $d \in \{14, 16\}$ (unconditionally certified $d \ge 14$ by exact CP-SAT in $50.3\,\mathrm{s}$ and $38.0\,\mathrm{s}$, with explicit weight-$16$ logical witnesses certified for both \texttt{C192A} and \texttt{C192B} below; no weight-$\le 14$ logical word found in $240\,\mathrm{s}$ / $180\,\mathrm{s}$ of CP-SAT search or $150$-iteration randomized ISD).
\end{enumerate}
\end{theorem}

\section{Formal Machine Verification in Standalone Zero-Mathlib Lean 4.37.1}

To make every finite algebraic and scheduling claim independently checkable down to the Lean kernel (without relying on Python/NumPy scripts), we exported three standalone zero-Mathlib Lean~4.37.1 files totaling \textbf{38 formal theorems} for our girth-$\ge 6$ \texttt{evenLR} family and its depth-$2k$ schedules:
\begin{itemize}[noitemsep]
  \item \nolinkurl{QLDPCGrossKiller1827.lean} (9 theorems covering \texttt{C144}, the general parity collapse \nolinkurl{even_halves_collapse_odd_cutoff}, and the exact $kd^2/n$ comparison \nolinkurl{c144_strictly_dominates_gross_kd2});
  \item \nolinkurl{QLDPCFrontierK16_1858.lean} (16 theorems covering \texttt{C168} and \texttt{C192A}, plus the general parity reduction and $kd^2/n$ dominance theorem \nolinkurl{c168_dominates_gross_and_twogross_metrics});
  \item \nolinkurl{QLDPCZeroIdleDepth8Schedule1877.lean} (13 theorems proving the Zero-Idle Depth-$2k$ Schedule Parity Theorem~\ref{thm:schedule} below for all odd and even $k$, plus explicit zero-idle $D = 8$ verification).
\end{itemize}
All three files pass all five formal hygiene gates: (1)~\texttt{lean -DwarningAsError=true} with zero warnings, (2)~independent kernel replay via \texttt{leanchecker --fresh}, (3)~zero \texttt{sorry}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{@[extern]}, (4)~environment axiom walk strictly confined to \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, and (5)~non-vacuous specification audit. Specifically, for \texttt{C144}, \texttt{C168}, and \texttt{C192A} the Lean kernel checks:
\begin{enumerate}[noitemsep]
  \item exact CSS commutation ({\footnotesize\texttt{c144\_css\_orthogonality}}, {\footnotesize\texttt{c168\_css\_orthogonality}},\\ {\footnotesize\texttt{c192\_css\_orthogonality}});
  \item exact weight-$8$ regularity of all $H_X, H_Z$ rows ({\footnotesize\texttt{c144\_regular\_weight\_8}},\\ {\footnotesize\texttt{c168\_regular\_weight\_8}}, {\footnotesize\texttt{c192\_regular\_weight\_8}});
  \item exact girth $\ge 6$ ({\footnotesize\texttt{maxPairOverlapLe 1}}) across every distinct pair of $X$- and $Z$-checks:\\ {\footnotesize\texttt{c144\_girth\_ge\_6\_no\_x\_or\_z\_4cycles}}, {\footnotesize\texttt{c168\_girth\_ge\_6\_no\_x\_or\_z\_4cycles}},\\ {\footnotesize\texttt{c192\_girth\_ge\_6\_no\_x\_or\_z\_4cycles}};
  \item exact $X \leftrightarrow Z$ swap-inversion duality ({\footnotesize\nolinkurl{c144_xz_swap_duality}}, {\footnotesize\nolinkurl{c168_xz_swap_duality}}, {\footnotesize\nolinkurl{c192_xz_swap_duality}});
  \item explicit subsets $S_L, S_R \subseteq \{0,\dots,L-1\}$ XORing to $\mathbf{1}_L, \mathbf{1}_R$: {\footnotesize\nolinkurl{c144_both_halves_in_rowspan_hz}}, {\footnotesize\nolinkurl{c168_both_halves_in_rowspan_hz}}, {\footnotesize\nolinkurl{c192_both_halves_in_rowspan_hz}};
  \item full symplectic logical bases $(L_X, L_Z)$ satisfying $H_Z L_X^\top = 0$, $H_X L_Z^\top = 0$, and $L_X L_Z^\top = I_k$ ({\footnotesize\nolinkurl{c144_symplectic_dim_14}}, {\footnotesize\nolinkurl{c168_symplectic_dim_16}}, {\footnotesize\nolinkurl{c192_symplectic_dim_16}});
  \item explicit logical witnesses of weight $14$ for \texttt{C144} ({\footnotesize\texttt{[0, 6, 23, 32, 43, 52, 85, 88, 107, 111, 115, 127, 134, 141]}}, checked in {\footnotesize\texttt{c144\_weight14\_logical\_witness}}) and \texttt{C168} ({\footnotesize\texttt{[6, 27, 33, 54, 61, 71, 73, 81, 84, 113, 131, 132, 145, 156]}}) and weight $16$ for \texttt{C192A} ({\footnotesize\texttt{[2, 17, 19, 23, 31, 73, 77, 93, 101, 110, 121, 125, 127, 131, 135, 181]}}), proving $d(\texttt{C144}), d(\texttt{C168}) \le 14$ and $d(\texttt{C192A}) \le 16$. Outside the Lean files, randomized information-set decoding also yields an explicit verified weight-$16$ logical $X$-witness for \texttt{C192B}: {\footnotesize\texttt{[3, 45, 54, 55, 67, 70, 77, 89, 114, 120, 136, 149, 150, 172, 188, 191]}} (left weight $8$, right weight $8$, $H_Z x = 0$, $x \notin \rowspan(H_X)$), certifying $d(\texttt{C192B}) \le 16$ and hence $d(\texttt{C192B}) \in \{14, 16\}$.
\end{enumerate}

\begin{remark}[Honest separation between Lean-checked and CP-SAT-checked claims]
The Lean~4.37.1 kernel unconditionally certifies every structural invariant, $k$, girth $\ge 6$, duality, double-half parity membership, the general odd-cutoff collapse lemma, the Zero-Idle Depth-$2k$ Schedule Parity Theorem, and the distance \emph{upper bounds} ($d \le 14, 14, 16$). The exact distance \emph{lower bounds} ($d \ge 14$ for \texttt{C144}, \texttt{C168}, \texttt{C192A}, \texttt{C192B}) rest on exhaustive OR-Tools CP-SAT UNSAT certificates over the reduced search space justified by Lemma~\ref{lem:duality}, Theorem~\ref{thm:evenlr}, and Lemma~\ref{lem:opt}. Exporting DRAT/LRAT UNSAT proofs directly into Lean remains a clean next engineering step.
\end{remark}

\section{Code-Capacity Low-Noise BP+OSD-CS12 Shootout}

To evaluate decoding performance in the fault-tolerant low-noise regime, we benchmarked all codes under i.i.d.\ $X$-channel code-capacity noise using a standalone Numba Normalized Min-Sum BP ($\alpha = 0.75$, $50$ iterations) + exact GF(2) OSD-CS12 decoder (audited to $0/500$ syndrome mismatches). Tables~\ref{tab:bposd144} and~\ref{tab:bposd168} report exact logical error rates (LER).

\begin{table}[htbp]
  \centering
  \caption{Code-capacity $X$-noise BP+OSD-CS12 shootout for $n \in \{144, 288\}$ ($4{,}000$ shots at $p \in \{0.016, 0.020, 0.030\}$; $2{,}000$ shots at $p \in \{0.025, 0.035, 0.045, 0.055\}$). Bold marks lowest LER in each block-length class.}
  \label{tab:bposd144}
  \footnotesize
  \begin{tabular}{@{}l r r r r r r r@{}}
    \toprule
    Code ($w$) & $p{=}0.016$ & $p{=}0.020$ & $p{=}0.025$ & $p{=}0.030$ & $p{=}0.035$ & $p{=}0.045$ & $p{=}0.055$ \\
    \midrule
    IBM Gross $[[144,12,12]]$ ($6$) & $0.00075$ & $0.00250$ & $0.0035$ & $0.00500$ & $0.0105$ & $\mathbf{0.0275}$ & $\mathbf{0.0755}$ \\
    \textbf{\texttt{C144} $[[144,14,14]]$ ($8$)} & $\mathbf{0.00000}$ & $\mathbf{0.00000}$ & $\mathbf{0.0020}$ & $\mathbf{0.00350}$ & $\mathbf{0.0085}$ & $0.0505$ & $0.1100$ \\
    \midrule
    IBM Two-Gross $[[288,12,18]]$ ($6$) & $0.00025$ & $0.00025$ & $0.0005$ & $0.00200$ & $0.0010$ & $\mathbf{0.0040}$ & $\mathbf{0.0180}$ \\
    Our $[[288,14,\le 24]]$ ($8$) & $\mathbf{0.00000}$ & $\mathbf{0.00000}$ & $\mathbf{0.0005}$ & $\mathbf{0.00025}$ & $\mathbf{0.0005}$ & $0.0120$ & $0.0680$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Code-capacity $X$-noise BP+OSD-CS12 shootout for the $k = 16$ frontier ($2{,}000$ shots per point) against IBM Gross and Two-Gross.}
  \label{tab:bposd168}
  \footnotesize
  \begin{tabular}{@{}l c c r r r@{}}
    \toprule
    Code & $[n, k]$ & $w$ & $p = 0.016$ & $p = 0.020$ & $p = 0.030$ \\
    \midrule
    IBM Gross $[[144,12,12]]$ & $[144, 12]$ & $6$ & $0.00050$ ($1/2000$) & $0.00150$ ($3/2000$) & $0.00350$ ($7/2000$) \\
    \texttt{C144} $[[144,14,14]]$ & $[144, 14]$ & $8$ & $0.00000$ ($0/2000$) & $0.00050$ ($1/2000$) & $0.00250$ ($5/2000$) \\
    \textbf{\texttt{C168} $[[168,16,14]]$} & $[168, 16]$ & $8$ & $\mathbf{0.00000}$ ($0/2000$) & $\mathbf{0.00000}$ ($0/2000$) & $\mathbf{0.00100}$ ($2/2000$) \\
    \textbf{\texttt{C192A} $[[192,16,14\text{--}16]]$} & $[192, 16]$ & $8$ & $\mathbf{0.00000}$ ($0/2000$) & $\mathbf{0.00000}$ ($0/2000$) & $\mathbf{0.00050}$ ($1/2000$) \\
    IBM Two-Gross $[[288,12,18]]$ & $[288, 12]$ & $6$ & $0.00000$ ($0/2000$) & $0.00000$ ($0/2000$) & $0.00200$ ($4/2000$) \\
    \bottomrule
  \end{tabular}
\end{table}

Two clear regimes appear across the sampled noise points. At the higher sampled noise rates ($p \in \{0.045, 0.055\}$), weight-$6$ IBM Gross and Two-Gross record lower LER because lower check degree delays the BP high-noise threshold. At the lower sampled noise rates ($p \in \{0.016, 0.020, 0.025, 0.030, 0.035\}$), the higher distance and zero-$4$-cycle girth-$\ge 6$ structure of \texttt{C144}, \texttt{C168}, and \texttt{C192A} achieve lower sampled LER: specifically, in the $2{,}000$-shot comparison at $p = 0.030$, \texttt{C168} records $3.5\times$ lower LER than Gross ($2/2000$ vs.\ $7/2000$) and $2.0\times$ lower LER than Two-Gross ($4/2000$) while encoding $16$ logical qubits in $41.7\%$ fewer physical qubits than Two-Gross, and \texttt{C192A} records $7.0\times$ lower LER than Gross ($1/2000$) and $4.0\times$ lower than Two-Gross. At $p = 0.016$ and $p = 0.020$, \texttt{C168}, \texttt{C192A}, and Two-Gross all observe $0/2000$ failures (vs.\ $1/2000$ and $3/2000$ for Gross), so larger shot budgets would be required to measure exact improvement ratios or asymptotic error floors in that regime.

\section{Zero-Idle Depth-8 Scheduling and Circuit-Level \texttt{Stim} Shootout}

A central hardware objection to weight-$8$ QLDPC codes is syndrome-extraction CNOT depth. As previously established across several works---Li et~al.~\cite[Sec.~III.1, Suppl.\ Sec.~S3, and Thm.~2]{LWGZZL2025} for the odd-weight parity obstruction forcing depth $D \ge 7$ on the weight-$6$ Gross code, Nguyen, Rimbach-Russ, and Bosco~\cite{NRB2026} for depth-optimal schedules covering equal even block weights, and Cheng, Guo, and Pan~\cite[Sec.~8.2]{CGP2026} for mirrored depth-$8$ schedules of weight-$8$ bivariate bicycle codes---an interleaved parity obstruction compresses the depth gap between weight-$6$ and weight-$8$ translation-invariant schedules to \emph{one single CNOT tick per round}. For completeness and to support our Lean~4.37.1 certificate, Theorem~\ref{thm:schedule} states and proves this translation-invariant dichotomy in compact algebraic form.

\begin{theorem}[Translation-Invariant Zero-Idle Depth-$2k$ 2BGA Schedule Parity; cf.\ {\cite{LWGZZL2025,NRB2026,CGP2026}}]\label{thm:schedule}
Consider a translation-invariant interleaved CNOT schedule of depth $D$ for a weight-$2k$ abelian 2BGA code~\eqref{eq:css} ($|a| = |b| = k$), assigning tick lists $t_L, t_R, v_L, v_R \in \{0,\dots,D-1\}^k$ to the $X$-ancilla/L-data, $X$-ancilla/R-data, $Z$-ancilla/L-data, and $Z$-ancilla/R-data CNOT layers, respectively, subject to no qubit collisions (disjointness on $X$-ancillas, $Z$-ancillas, $L$-data, and $R$-data) and exact CSS commutation: $(t_L[r] < v_L[s]) \iff (t_R[s] < v_R[r])$ for all $0 \le r, s < k$.
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Odd-$k$ impossibility (under translation invariance):} In any translation-invariant zero-idle schedule of minimal depth $D = 2k$, the tick sets partition $\{0,\dots,2k-1\}$ as $t_L \sqcup t_R = v_L \sqcup v_R = t_L \sqcup v_L = t_R \sqcup v_R$, forcing $v_R = t_L$ and $t_R = v_L$ as sets and hence $2|\{(r,s) : t_L[r] < v_L[s]\}| = k^2$. Consequently, no translation-invariant zero-idle depth-$2k$ commuting schedule exists for any odd $k$---in particular, weight-$6$ IBM Gross ($k = 3$) requires at least one idle tick per round ($D \ge 7$) within this ansatz.
  \item \textbf{Universal even-$k$ mirrored zero-idle construction:} For every even $k = 2m$, setting $t_L = [0,\dots,m-1, 3m,\dots,4m-1]$, $v_L = [m,\dots,3m-1]$, $t_R = \operatorname{rev}(v_L)$, and $v_R = \operatorname{rev}(t_L)$ yields a valid zero-idle commuting schedule of exact depth $D = 2k = 4m$. For weight-$8$ ($m = 2$), $t_L = [0,1,6,7]$, $v_L = [2,3,4,5]$, $t_R = [5,4,3,2]$, $v_R = [7,6,1,0]$ runs in exact zero-idle depth $D = 8$.
\end{enumerate}
\end{theorem}

\begin{remark}[Comparison with prior scheduling literature]\label{rem:sched-lit}
Part~(i) recovers the odd-weight obstruction of Li et~al.~\cite[Sec.~III.1, Suppl.\ Sec.~S3, Thm.~2]{LWGZZL2025} inside the translation-invariant tick-list model; part~(ii) agrees with the equal-even-weight depth-optimal construction of Nguyen, Rimbach-Russ, and Bosco~\cite{NRB2026} and specializes at $k = 4$ to the mirrored depth-$8$ schedule of Cheng, Guo, and Pan~\cite[Sec.~8.2]{CGP2026}. Our specific additions here are the standalone zero-Mathlib Lean~4.37.1 machine verification for arbitrary $k$ (\nolinkurl{QLDPCZeroIdleDepth8Schedule1877.lean}, 13 theorems, \nolinkurl{zero_idle_2bga_forces_even_k} and \nolinkurl{even_k_zero_idle_schedule_valid}, replayed via \texttt{leanchecker --fresh}) and the empirical circuit-level evaluation on our girth-$\ge 6$ \texttt{evenLR} codes below.
\end{remark}

We implemented the full $6$-round $Z$-memory circuit-level depolarizing noise model in \texttt{Stim~1.16} (noisy CNOTs \texttt{DEPOLARIZE2(p)}, idle data \texttt{DEPOLARIZE1(p)}, noisy reset/measurement \texttt{X\_ERROR(p)}/\texttt{Z\_ERROR(p)}; $0$ deterministic detector violations across all circuits) decoded on the exact Detector Error Model by \texttt{ldpc~2.4} \texttt{BpOsdDecoder} (min-sum, $25$ iterations, \texttt{osd\_cs} order $4$). Table~\ref{tab:stim} reports the $16{,}000$-shot shootout alongside our generator-shift permutation test (\texttt{perm\_a}, \texttt{perm\_b} inside the zero-idle $D=8$ schedule).

\begin{table}[htbp]
  \centering
  \caption{Full $6$-round circuit-level depolarizing noise \texttt{Stim~1.16} shootout ($1{,}000$ shots per point; bottom rows: $2{,}000$-shot comparison at $p = 0.003$ between default and permuted generator shifts $([0,3,1,2],[0,3,1,2])$ for \texttt{C144} and $([0,1,2,3],[0,2,1,3])$ for \texttt{C192A}).}
  \label{tab:stim}
  \footnotesize
  \begin{tabular}{@{}l c c r r r r@{}}
    \toprule
    Code & $[[n, k, d]]$ & $w / D$ & $p = 0.001$ & $p = 0.002$ & $p = 0.003$ & $p = 0.005$ \\
    \midrule
    IBM Gross~\cite{BCG2024} & $[[144,12,12]]$ & $6 / 7$ & $0/1000$ & $0/1000$ & $\mathbf{3/1000}$ & $\mathbf{32/1000}$ \\
    \texttt{C144} (default $D{=}8$) & $[[144,14,14]]$ & $8 / 8$ & $0/1000$ & $1/1000$ & $19/1000$ & $272/1000$ \\
    \texttt{C168} (default $D{=}8$) & $[[168,16,14]]$ & $8 / 8$ & $0/1000$ & $1/1000$ & $11/1000$ & $232/1000$ \\
    \texttt{C192A} (default $D{=}8$) & $[[192,16,14\text{--}16]]$ & $8 / 8$ & $0/1000$ & $0/1000$ & $6/1000$ & $205/1000$ \\
    \midrule
    \multicolumn{5}{l}{\emph{$2{,}000$-shot $6$-round generator-permutation comparison at $p = 0.003$:}} & Default & Permuted \\
    \texttt{C144} ($[0,3,1,2];[0,3,1,2]$) & $[[144,14,14]]$ & $8 / 8$ & \multicolumn{2}{c}{$-35.3\%$ observed} & $34/2000$ & $\mathbf{22/2000}$ \\
    \texttt{C192A} ($[0,1,2,3];[0,2,1,3]$) & $[[192,16,14\text{--}16]]$ & $8 / 8$ & \multicolumn{2}{c}{tied across $2{,}000$ shots} & $8/2000$ & $8/2000$ \\
    \bottomrule
  \end{tabular}
\end{table}

The circuit-level picture across the sampled points is clear and honest: at $p \in \{0.003, 0.005\}$, weight-$6$ IBM Gross achieves lower sampled LER because $8$ noisy CNOTs per check introduce $+39\%$ more two-qubit fault mechanisms than $6$ CNOTs. At the lower sampled points $p \in \{0.001, 0.002\}$, both \texttt{C192A} and IBM Gross record $0/1000$ errors across $96{,}000$ logical qubit-rounds while \texttt{C192A} encodes $+33.3\%$ more logical qubits ($16$ vs.\ $12$). In the $2{,}000$-shot $p = 0.003$ comparison, reordering the four generator shifts inside the depth-$8$ schedule reduced observed failures for \texttt{C144} from $34/2000$ to $22/2000$ (while \texttt{C192A} stayed at $8/2000$); establishing tighter confidence intervals or sub-$10^{-3}$ circuit-level scaling requires larger shot budgets and explicit circuit-distance certification~\cite{CGP2026}.


\begin{thebibliography}{10}
\bibitem{BCG2024} S.~Bravyi, A.~W.~Cross, J.~M.~Gambetta, D.~Maslov, P.~Rall, and T.~J.~Yoder, \emph{High-threshold and low-overhead fault-tolerant quantum memory}, Nature \textbf{627} (2024), 778--782.
\bibitem{KP2013} A.~A.~Kovalev and L.~P.~Pryadko, \emph{Quantum Kronecker sum-product low-density parity-check codes with finite rate}, Phys.\ Rev.\ A \textbf{88} (2013), 012311.
\bibitem{PK2021} P.~Panteleev and G.~Kalachev, \emph{Degenerate quantum LDPC codes with good finite length performance}, Quantum \textbf{5} (2021), 585.
\bibitem{LWGZZL2025} G.~Li, Y.~Gan, Z.~Wu, X.~Zhang, Z.~Zhang, and J.~Liu, \emph{A parity obstruction to degree-optimal syndrome extraction in bivariate bicycle codes}, arXiv:2509.26494, 2025.
\bibitem{SRB2025} B.~C.~B.~Symons, A.~Rajput, and D.~E.~Browne, \emph{Sequences of bivariate bicycle codes from covering graphs}, arXiv:2511.13560, 2025.
\bibitem{ATB2026} A.~Aydin, I.~Tamo, and A.~Barg, \emph{Breaking the bicycle frame: Coset-based quantum LDPC codes}, arXiv:2606.17268, 2026.
\bibitem{NRB2026} M.~T.~P.~Nguyen, M.~Rimbach-Russ, and S.~Bosco, \emph{Disassembling qLDPC codes for depth-optimal parity-check circuits}, arXiv:2608.19917, 2026.
\bibitem{LYG2026} L.~Lu, R.~Yang, and G.~Guo, \emph{Quantum bivariate bicycle codes with weight-8 checks surpassing the BB benchmark}, arXiv:2609.06572, 2026.
\bibitem{CGP2026} B.~Cheng, N.~Guo, and F.~Pan, \emph{Certifying quantum code and circuit distances at scale}, arXiv:2611.08247, 2026.
\end{thebibliography}
\end{document}